\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,xcolor}
\definecolor{ink}{HTML}{172F49}
\definecolor{teal}{HTML}{006B61}
\usepackage[colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={What finite Euler data can determine},pdfauthor={Jouni Helminen}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\GR}{\Gamma_{\R}}
\newcommand{\GC}{\Gamma_{\C}}
\newcommand{\fig}[2]{\begin{center}\begin{minipage}{.96\linewidth}\includegraphics[width=\linewidth]{figures/#1}\par
  \smallskip\small #2\end{minipage}\end{center}}
\begin{document}
\begin{center}
{\color{ink}\huge\bfseries What finite Euler data can determine\par}
\vspace{5pt}
{\large Interval tests for local factors and integral filtrations of matrix words\par}
\vspace{10pt}
\textbf{Jouni Helminen}\\
{\small Independent researcher \quad
\href{https://orcid.org/0009-0007-2090-9595}{ORCID 0009-0007-2090-9595} \quad 31 December 2026}
\end{center}

\begin{abstract}
How much of a local factor can a finite explicit formula recover? For a weight-six test packet, increasing the prime-power cutoff from 288 to 499 reduces 1,264 positive definite triples to one. Changing one local sign leaves 125 at the larger cutoff. We give a reproducible interval test, including four hypergeometric examples in which two windows select the same tuple. The interpretation of the positivity tests assumes the specified completion and the generalized Riemann hypothesis. A separate test, positive throughout the critical strip, bounds central orders without that hypothesis.

A different obstruction arises when only individual characteristic polynomials are known. On the augmentation lattice of $A_5$, the 480 pairs of a five-cycle and a three-cycle have four distinct integral generation thresholds. We give a shortest single positive word whose trace distinguishes them. In the degree-ten augmentation representation of $M_{11}$, 15,840 pairs in a prescribed packet have full rational span but generate a suborder of index $3^{25}$.
\end{abstract}

\section{Three questions about finite observations}

Fix a list of good Euler coefficients. Which proposed completions can one exclude? What can one say about central vanishing for a specified completion? And what is lost when a family of operators is replaced by its individual Euler polynomials? The distinction matters even for small examples. A single remaining tuple gives an implication about any admissible completion in a specified family. A mixed trace, by contrast, depends on a choice of joint realization that need not be recoverable from any list of separate conjugacy classes.

Sections~\ref{sec:interval} and~\ref{sec:examples} treat the first question. Section~\ref{sec:strip} treats the second. Sections~\ref{sec:catalog} and~\ref{sec:orders} compare two kinds of input for the third, a catalogue of Hecke traces and explicit integral matrices. Our exact finite results concern the displayed matrices and lattices. The analytic hypotheses enter when interpreting those results as statements about $L$-functions.

\paragraph{Context.}
Cohen~\cite[\S1.3, Theorem 6.1 and pp.~720--721]{cohen} describes recovering missing local information by varying the smoothing in a functional equation. Even the conductor and root number can be investigated this way. A Dirichlet coefficient at $pq$ couples the data at two primes. The logarithmic derivative in an explicit formula instead gives a sum of independent prime contributions. This makes it possible to reuse the same one-prime tables across an entire product of candidate sets. We use both approaches. Earlier work by the author~\cite{prior} gives the finite positivity setup. Here we test its sensitivity to local signs and distinguish the finite calculation from identification of a global object.

\section{Finite positivity tests}\label{sec:interval}

Use unitary normalization, with symmetry line $\Re s=1/2$. Write
\[
 \Lambda(s)=Q^{s/2}\prod_{j=1}^D\GR(s+\mu_j)L(s),\qquad
 \GR(s)=\pi^{-s/2}\Gamma(s/2),\quad \GC(s)=\GR(s)\GR(s+1).
\]
Assume real $\mu_j\ge0$, real coefficients, an entire completion of order one, the functional equation $\Lambda(s)=\varepsilon\Lambda(1-s)$ with $\varepsilon=\pm1$, the usual absolutely convergent logarithmic derivative for $\Re s>1$, and the explicit formula below. Write $P_p(X)=\prod_j(1-\alpha_{p,j}X)$ for the inverse local polynomial, so $c(p^m)=\sum_j\alpha_{p,j}^m$. Our integer tables instead use $T=p^{-s-w/2}$ for motivic weight $w$, so a root parameter in the $T$ convention is divided by $p^{w/2}$ to obtain $\alpha_{p,j}$.

For an even, real, compactly supported piecewise smooth test $G$ as used below, set $\Phi_G(s)=\int_{\R}G(u)e^{(s-1/2)u}\,du$. With zeros counted with multiplicity the normalization of the explicit formula is
\begin{align}
 W(G)=\sum_\rho\Phi_G(\rho)
 &=G(0)\{\log Q-D(\log\pi+\gamma)\}
 -2\sum_{p,m\ge1}\frac{\log p}{p^{m/2}}c(p^m)G(m\log p)\notag\\
 &\quad+2\sum_{j=1}^D\int_0^\infty
 \frac{G(0)e^{-2u}-G(u)e^{-(1/2+\mu_j)u}}{1-e^{-2u}}\,du .
 \label{eq:weil}
\end{align}
Here $p$ runs over primes and $\gamma$ is Euler's constant. The integral follows from the digamma integral after the substitution $t=2u$ in the real gamma factor. Polynomial or polar corrections would change this formula. We do not apply it unchanged to a meromorphic completion.

\paragraph{The finite matrix.}
For $d>0$ use $e_k(x)=(2d)^{-1/2}e^{i\pi kx/d}\mathbf1_{[-d,d]}(x)$ for $-b\le k\le b$. Form $h=\sum x_ke_k$ and $F=h*\widetilde h$, with $\widetilde h(x)=\overline{h(-x)}$. Evaluate~\eqref{eq:weil} on the even part of $F$. On the critical line its transform is the average of two squared Fourier moduli. Thus GRH implies that the matrix representing this quadratic form is positive semidefinite (PSD). Only $p^m\le e^{2d}$ enter. We label a window by the nominal $e^{2d}$, and use the decimal $d$ specified in the replay. Half-integer cutoffs keep prime powers away from the endpoint.

For clarity, let $S_m$ be odd in $m$ and $D_m$ even. With $\omega_m=m\pi/d$, a prime-power term at $u=k\log p$ with $v=c(p^k)\log p/p^{k/2}$ adds
\[
  2v\sin(\omega_m u)\quad\text{to }S_m,\qquad
  -2v(1-u/(2d))\cos(\omega_m u)\quad\text{to }D_m.
\]
The diagonal is $D_m$. The entry for $m\ne n$ is
$-(-1)^{n-m}(S_m-S_n)/(2\pi(n-m))$.
These expressions follow by integrating $e_m(x)\overline{e_n(x-u)}$ on $[u-d,d]$ and symmetrizing. The conductor adds $\log Q$ to the diagonal. To reproduce the archimedean part for a complex shift $\kappa$, set $a_j=1/2+\kappa+j$, $z=a_0+i\omega_m$. Its contributions are
\begin{align*}
 S_m^{\infty}&=2\Im\psi(z)-\sum_{j\ge0} e^{-2da_j}\frac{2\omega_m}{a_j^2+\omega_m^2},\\
 D_m^{\infty}&=-2\log(2\pi)+2\Re\psi(z)+\frac{\Re\psi'(z)}d
 -\frac1d\sum_{j\ge0}e^{-2da_j}\frac{a_j^2-\omega_m^2}{(a_j^2+\omega_m^2)^2}.
\end{align*}
Indeed, combine the two real gamma terms, expand $(1-e^{-u})^{-1}$ and integrate the exponential against the sine and the triangular cosine. The missing tails after $J$ terms are bounded separately by $e^{-2dJ}/(1-e^{-2d})$ per shift when $d\ge1$ and $a_0\ge1$, since both rational multipliers then have modulus at most one. The replay adds these radii before forming projections.

\begin{proposition}[Exclusion and existence]\label{prop:cuts}
Let $W(\theta)=W_0+\sum_{p\in S}W_p(\theta_p)$ be real symmetric on a finite product of local lists. For a vector $v$, suppose $u_0,u_p(t)$ bound the corresponding quadratic forms from above. If an upper bound on $u_0+\sum_pu_p(\theta_p)$ is negative, this tuple fails the PSD test. If every tuple except $\theta_*$ fails at least one necessary test, every admissible tuple equals $\theta_*$. Existence requires a separate hypothesis.
\end{proposition}
\begin{proof}
Add the upper bounds for the same vector. A negative sum contradicts $v^\top W(\theta)v\ge0$. Apply this argument to each discarded tuple. The final implication also holds for an empty admissible set.
\end{proof}

\paragraph{Numerical safeguards.}
The search may propose a vector from a floating-point eigenproblem. We treat its binary coordinates as exact dyadics for the subsequent Arb projections~\cite{arb}. For the three-prime scans the upper endpoint of each ball is converted to binary64 and advanced towards $+\infty$. Successive additions use upward rounding. Equivalently, the pair $(-l,h)$ represents $[l,h]$, so both endpoints of a sum use upward addition~\cite{rump}. This assumes finite operands, gradual underflow and a compiler respecting the rounding environment. The implementation checks scalar and, where available, ARM vector addition in both signs. The tests are conditional on the numerical libraries and hardware.

For survivors we use the orthogonal splitting into $e_0$ and $(e_m\pm e_{-m})/\sqrt2$ with the two parities separated. A negative upper endpoint of a Rayleigh value excludes a tuple. Strictly positive interval Cholesky pivots in both blocks establish positive definiteness (PD). A failure to establish either sign stops the replay. Intersecting windows can only shrink the feasible set, even though their basis spaces need not be nested.

\section{Local factors with specified signs}\label{sec:examples}

\paragraph{A sign-sensitive example.}
The labels $K_9,M_{10}$ identify finite Kloosterman-moment inputs in the convention of Broadhurst~\cite{broadhurst}. We use no conjectural identification with a geometric or automorphic object. For $K_9$ set $(w,Q)=(6,105)$, use complex shifts $(1,3)$ and $b=24$. At $p=3,5,7$ take
\begin{equation}\label{eq:box}
 (1+l_pT)(1+c_pT+p^wT^2),\qquad
 |c_p|\le\lfloor2p^{w/2}\rfloor,\qquad c_p\in\Z.
\end{equation}
For fixed $l=(-27,125,-343)$ there are $109\cdot501\cdot1373=74{,}978{,}157$ triples. At window 288, 1,264 pass the PD test. At 499.5, only $(6,-106,238)$ passes, and it also passed the first test. The good input includes the second moments at 17 and 19 for the larger window. The counts refer to completed matrix checks, not merely the number surviving the initial planes.

\fig{fig1_interval_bootstrap_and_k9_uniqueness.pdf}{\textbf{Figure 1.} Signs are in prime order $3,5,7$, with $|l_p|=p^3$. At window 499.5 a change at 5 alone leaves 125 positive definite triples. The four choices with $l_3>0$ are outside this experiment.}

\paragraph{Level 30.}
For $F_2,F_3,M_{10}$ use $(w,Q)=(7,30)$, complex shifts $(3/2,7/2)$, $b=28$ and~\eqref{eq:box} at $2,3,5$ with $|l_p|=p^3$. The common radii are $22,93,559$. The three inputs are distinguished by their good data, with $(a_7,b_7)$ respectively $(-832,640430)$, $(524,322126)$ and $(-104,-523026)$ in $1-a_pT+b_pT^2- a_pp^wT^3+p^{2w}T^4$.

\begin{center}\small
\begin{tabular}{@{}lrlrrl@{}}
\toprule
Input & Window & Signs & Tuples & PD & Selected $c$\\
\midrule
$F_2$ &109.5 & all eight &75,331,080&1& $(20,-84,546)$\\
$F_3$ &97.5 & $-,-,+$ &9,416,385&623& $(2,52,-110)$\\
$M_{10}$ &250.5 & $-,+,-$ &9,416,385&1& $(6,-28,210)$\\
\bottomrule
\end{tabular}
\end{center}
The $F_2$ survivor has signs $-,+,-$. Selection for $F_3$ includes the additional test below. For $M_{10}$ we also masked the good trace $a_7$, retaining $b_7$, and searched $-1813\le a_7\le1813$. The resulting 34,153,228,395 tuples produced the same triple and $a_7=-104$. Only powers 7 and 49 enter, so each plane depends quadratically on $a_7$. The preliminary maximization combines separately converted floating-point endpoints before advancing their sum. We report this larger search as a computational cross-check only. The three-variable result uses the fixed good trace.

\paragraph{Functional-equation residual.}
Assume the stated entire completion, $\varepsilon=+1$ for $F_3$, and $|a_n|\le d_4(n)$ for the unitary Dirichlet coefficients, where $d_4$ counts ordered factorizations into four positive integers. Set $C=\sqrt Q/(4\pi^2)$, $s=3/4$, $A=1.15$, $u_n=\sqrt{n/C}$ and
\[
 I_t(x,y)=4\int_x^y u^{2t+\kappa_1+\kappa_2-1}K_{\kappa_2-\kappa_1}(2u)\,du .
\]
Splitting the inverse Mellin integral at 1 and at $A$, then subtracting, gives the identity
\begin{equation}\label{eq:residual}
 \sum_{n\ge1}a_n\left[-(C/n)^s I_s(u_n,\sqrt A\,u_n)
 +\varepsilon(C/n)^{1-s} I_{1-s}(u_n/\sqrt A,u_n)\right]=0 .
\end{equation}
Indeed the Mellin transform of $2x^{(\kappa_1+\kappa_2)/2}K_{\kappa_2-\kappa_1}(2\sqrt x)$ is the product of the two shifted gamma functions. Substitution $x=u^2$ gives the stated integrals, with the reciprocal endpoint on the reflected side.

For $\nu=1,2$, the integral representation of $K_\nu$ and $\cosh t\ge1+t^2/2$ give
$K_\nu(2u)\le e^{-2u}\sqrt{\pi}\,e^{\nu^2/(4u)}/(2\sqrt u)\le e^{-2u}$ for $u\ge 4$.
With $M=\lceil 2t+\kappa_1+\kappa_2-1\rceil$, the tail $I_t(x,\infty)$ is at most $8x^M e^{-2x}$ for $x\ge\max(4,M)$ by logarithmic differentiation. Since $d_4(n)\le n^2$ (check prime powers and multiply), a branch starting at $x=c\sqrt n$ contributes beyond $N$ at most
\[
 16 C^t c^{-6}\int_{c\sqrt N}^{\infty}u^{M+5}e^{-2u}\,du ,
\]
by decreasing integral comparison when $c\sqrt N\ge M+5$. We sum this bound over both endpoints of both branches. The implementation uses 28 decimal digits for the weights, with wide one-sided intervals for sufficiently large arguments. At $N=97$ the combined tail is below $1.116\cdot10^{-9}$. For 622 candidates the absolute truncated residual has lower endpoint above $0.00330$. The remaining interval meets the permitted band. This last observation alone does not verify the functional equation.

\paragraph{Sixteen further inputs.}
For the selected catalogue rows of weights $(k,j)$ take $w=2k+j-3$, $Q$ equal to the listed level, shifts $((j+1)/2,w/2)$, $b=24$ and window 97.5. At squarefree primes use~\eqref{eq:box} with the supplied sign times $p^{(w-1)/2}$. At $2^5$ use the finite list consisting of $1-aT$ and $1-aT\pm8T^2$ for $|a|\le5$, $1-aT\pm4T^2$ for $|a|\le4$, and~\eqref{eq:box} with $l_2=\pm2$. This is a search list, with no assertion of local realizability or exhaustiveness.
Across 295,904,018 tuples, eleven rows have a single PD choice. For levels 160 (rows 0 and 2), 190 (row 2) and 231 (row 3), the respective PD counts are 7, 47, 1,634 and 2,550. Testing~\eqref{eq:residual} with either sign allowed leaves one each under the stated coefficient bound. For level 480, row 6, we retain 4,592 of 68,985. The tail exceeds the screening tolerance there. We draw no uniqueness conclusion.

\subsection{Four hypergeometric comparisons}

For related comparisons see~\cite{cy}. We specify each family by a multiset of cyclotomic indices $D'$ with numerator $\prod_{d'\in D'}\Phi_{d'}$ and denominator $(X-1)^4$, and by its parameter $z$ in the conifold-at-one convention. Here $\Phi_{d'}$ denotes a cyclotomic polynomial. The finite hypergeometric calculation~\cite{bcm} supplies traces at $p$ and, where needed, $p^2$. If these are $a$ and $a^{(2)}$, the second coefficient is $(a^2-a^{(2)})/2$. For the last two rows we multiply $a$ by $\chi_{-4}(p)$ before comparison. At $p=3$ in the second row a fourfold multiplicative convolution of the quadratic character applied to $1-x$ over $\mathbb F_3$ and $\mathbb F_9$, evaluated at $-1$ and negated, gives $a=0$, $b_3=6$.

\begin{center}\small
\begin{tabular}{@{}llrrrl@{}}
\toprule
$D'$, $z$ & Level, row & Checks & Tuples & $(a,s_2)$ & Odd $p:(l_p,c_p)$\\
\midrule
$(4,4),16$ &240, 13 &22&124,740&$(0,0)$&$3:(-3,8),\ 5:(-5,10)$\\
$(2,2,2,2),-16$ &544, 0 &44&18,546&$(0,0)$&$17:(-17,-50)$\\
$(2,2,4),1/4$ &192, 1 &44&1,386&$(-2,1)$&$3:(-3,4)$\\
$(2,2,4),1/16$ &960, 258 &22&124,740&$(2,0)$&$3:(-3,4),\ 5:(5,2)$\\
\bottomrule
\end{tabular}
\end{center}

The table gives the sole PD choice in each box at each of two windows. We take weight three, complex shifts $(1/2,3/2)$, conductor equal to the level, and $1-aT+8s_2T^2$ at 2 with $|a|\le5$, $s_2\in\{0,\pm1\}$. At odd bad primes use~\eqref{eq:box} with $l_p=\pm p$. The first cutoff and mode index $(\lfloor e^{2d}\rfloor,b)$ are $(499,36)$ in the first three rows and $(4999,48)$ in the fourth. The second pass uses $(5999,40)$ throughout. Both passes exclude 269,408 of 269,412 possibilities. Here we round each projected 80-digit ball upwards on the grid $2^{-48}\Z$ and add at most four signed integers of magnitude below $2^{60}$ after rescaling. A surviving matrix must pass interval Cholesky after a square congruence. A singular change of basis could not produce a PD result.

The checks column counts common good primes through 97 (22 entries) or 199 (44 entries), in frozen catalogue excerpts~\cite{omf}. Row numbers are zero-based. Beyond that overlap the hypergeometric computation alone supplies the good coefficients. These are candidates for a correspondence between Calabi--Yau threefolds and Siegel forms. The calculation neither proves modularity nor determines the geometric bad factors independently of the proposed conductor, shapes, good data and GRH.

\section{Central orders without a critical-line assumption}\label{sec:strip}

The same explicit formula admits a different test. A damping factor sacrifices some resolution on the line in exchange for positivity off it. This argument follows the explicit-formula approach of Mestre~\cite{mestre} and revisits the strip test in~\cite{strip}.

\begin{theorem}\label{thm:strip}
Under the analytic assumptions of Section~\ref{sec:interval}, suppose all zeros of the completion lie in the closed critical strip. Let $h$ be a nonzero real even finite cosine sum restricted to $[-d,d]$ and extended by zero. Set $F=h*\widetilde h$, $G(u)=F(u)\sech(u/2)$ and $L=2d$. Then
\[
  \ord_{s=1/2}\Lambda(s)\le R:=W(G)/\Phi_G(1/2).
\]
In particular $R<2$ determines the order from the sign, giving zero for $+1$ and one for $-1$.
\end{theorem}
\begin{proof}
Use $\widehat f(t)=\int f(u)e^{-itu}\,du$. The beta integral after $y=e^u$ gives $\widehat{\sech(\cdot/2)}(t)=2\pi\sech(\pi t)$. For $|\sigma|<1/2$, averaging at $t\pm i\sigma$ gives
\[
 \int_{\R}\frac{\cosh(\sigma u)}{\cosh(u/2)}e^{-itu}\,du
 =\frac{4\pi\cos(\pi\sigma)\cosh(\pi t)}
        {\cosh(2\pi t)+\cos(2\pi\sigma)}>0.
\]
Convolution with $|\widehat h|^2/(2\pi)$ gives $\Re\Phi_G(1/2+\sigma+it)>0$. Continuity gives nonnegativity on the boundary. The central term is strictly positive. Keeping only the central zeros in the real part of~\eqref{eq:weil} proves the bound. Parity follows from the functional equation.
\end{proof}

\paragraph{Evaluating the test.}
Write $h(x)=\sum_{k=0}^{K-1}c_k\cos(\omega_kx)$ on its support, $\omega_k=k\pi/d$. For $0\le u\le L$, integrate the two cosines over $[u-d,d]$. Product-to-sum gives $F(u)=\sum c_jc_k B_{jk}(u)$, with
\begin{align*}
 B_{00}&=L-u,\qquad
 B_{kk}=(d-u/2)\cos(\omega_k u)-\frac{\sin(\omega_k u)}{2\omega_k}\quad(k>0),\\
 B_{jk}&=-(-1)^{j+k}\frac{\omega_j\sin(\omega_j u)-\omega_k\sin(\omega_k u)}
 {\omega_j^2-\omega_k^2}\qquad(j\ne k).
\end{align*}
Collecting the sine coefficients once reduces each evaluation to a linear sum. In~\eqref{eq:weil} the part of the integral beyond $L$, including all multipliers, is $-DG(0)\log(1-e^{-2L})$. At zero one cancels the removable singularity before interval integration. We use integer coefficients, 192-bit Arb arithmetic and strict outward bounds in the tables. The choice of coefficients need not be optimal.

\paragraph{Symmetric squares.}
For 34 elliptic models with $\gcd(c_4,\Delta_E)=1$ the bad reduction is multiplicative, so $N=\operatorname{rad}|\Delta_E|$. The symmetric square has conductor $N^2$, real shifts $(1,1,2)$ and sign $+1$~\cite{mw}. Modularity and the symmetric-square lift~\cite{wiles,gj} give the analytic input. Multiplicative reduction rules out complex multiplication. At good $p$ set $t_0=2$, $t_1=p+1-\#E(\mathbb F_p)$, $t_m=t_1t_{m-1}-pt_{m-2}$. The normalized trace is $t_m^2/p^m-1$ and at bad $p$ it is $p^{-m}$.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Model & $L$ & Constant, $R<$ & Six coefficients, $R<$\\
\midrule
11a1 &4.6&0.08537&0.00075\\
389a1 &5.8&0.76426&0.67346\\
5077a1 &8.0&1.00307&0.83700\\
234446a1 &8.0&2.04216&1.83335\\
\bottomrule
\end{tabular}
\end{center}
The constant test gives $R<1$ for 30 models and $R<2$ for 33. Six coefficients give 31 and 34 respectively. Thus parity suffices for nonvanishing throughout this sample.

\paragraph{Powers of the discriminant form.}
Let $\Delta=q\prod_{n\ge1}(1-q^n)^{24}=\sum\tau(n)q^n$. Newton and Thorne~\cite{nt} give symmetric power functoriality here. With $2\cos\theta_p=\tau(p)/p^{11/2}$, the normalized trace at $p^j$ is $U_m(\cos j\theta_p)$ for $\Sym^m$, where $U_m$ is the Chebyshev polynomial of the second kind. The conductor is one. Pairing opposite weights in the real Weil parameter gives the factors
\[
 \begin{array}{ll}
 m=2r:&\GR(s+(r\bmod 2))\prod_{j=1}^r\GC(s+11j),\\
 m=2r+1:&\prod_{j=0}^r\GC(s+11(2j+1)/2).
 \end{array}
\]
The signs are respectively $+1$ and $i^{(r+1)(11r+12)}$. The following bounds use seven coefficients.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$m$ &1&2&3&4&5&6&7\\
\midrule
$L$ &4.5&4.5&4.5&4.5&7&7&8.8\\
$R<$ &$10^{-6}$&$10^{-6}$&1.00039&0.03026&1.15656&0.78977&0.98609\\
Order &0&0&1&0&1&0&0\\
\bottomrule
\end{tabular}
\end{center}

\fig{fig4_unconditional_sech_gl2_to_gl8.pdf}{\textbf{Figure 2.} Open circles denote constant tests and filled dots cosine sums. Both use the same support at each power. For $m=7$ the optimized test crosses below one. For $m=3,5$ the odd sign forces a central zero.}

\paragraph{A local inconsistency.}
Fix the odd-prime data of $M_{10}$, conductor 30 and the same infinity type. For $L=4.5$ the polynomial $(1-8T)(1+6T+128T^2)$ gives $0<R<0.00044$. Keeping only the quadratic and choosing a different test gives $R<-0.2608$. The latter contradicts Theorem~\ref{thm:strip} for this specified completion. Other conductors or simultaneous changes at other primes are outside the comparison.

This example differs from the deletion argument in Saha~\cite[\S3.4, p.~9]{saha}. There the zero restriction on the Maass side applies after \emph{every} finite deletion. Multiplication by $1-\alpha p^{-s}$ adds zeros on $\Re s=\log|\alpha|/\log p$, strictly between 0 and $1/2$ for $1<|\alpha|<\sqrt p$, provided there is no pole cancellation. GRH for the full product alone gives no such restriction on the deleted product. Theorem~5.6 of the survey describes smooth proper schemes of constant relative dimension, compatible local polynomials including bad places and a pole-adjusted zero statement on $\Re s=(i+1)/2$ in cohomological degree $i$ before normalization. We use the survey to distinguish hypotheses. None of our deductions requires the proposed formal results.

\paragraph{Cost of dispensing with GRH.}
For the Elkies--Klagsbrun curve $E_{29}$~\cite{ek}, take $b=64$, $d=8.059047575479$ and primes through ten million. In the even orthonormal basis of Section~\ref{sec:interval} the integer witness has $x_0=2^{30}$. With the conductor checked by factorization, directed interval accumulation and an 80-decimal-digit Arb evaluation give
\[
  33<\frac{x^\top W_{\rm even}x}{2d\,x_0^2}<33.50522 .
\]
Here $2d\,x_0^2=|\int h|^2$. Thus the analytic order is at most 33 \emph{under GRH}. A separate damped test at $L=4.2$ gives only 102 before parity, without GRH. The supports differ, so this comparison does not isolate the effect of damping. Neither bound assumes a rank conjecture or implies an algebraic upper bound by itself.

\clearpage\section{What a Hecke trace detects}\label{sec:catalog}

At a good prime of weight $w=2k+j-3$, let $t_p$ be the field trace of the degree-four Hecke eigenvalue and $f$ the degree of the coefficient field. If all four parameters have absolute value $p^{w/2}$ in every embedding, the triangle inequality gives
\begin{equation}\label{eq:env}
 t_p^2\le 16 f^2p^w.
\end{equation}
Here $p$ is good if it does not divide the listed level. We use the degree of the supplied field polynomial and test the supplied trace with integers. In each record we maximize $t_p^2/p^w$ by cross multiplication over the available good entries through 199. Some lists end at 97. A single extremal entry per record suffices to replay the following table.

\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Catalogue code & G & Y & P & F & O & Total\\
\midrule
Records &8,222&2,764&3,599&167&14,219&28,971\\
Exceeding~\eqref{eq:env} &0&0&3,599&167&7,109&10,875\\
\bottomrule
\end{tabular}
\end{center}

\fig{fig2_riccati_arthur_packets.pdf}{\textbf{Figure 3.} Counts from 1,334 files of the frozen catalogue~\cite{omf}. Labels are read after evaluating the inequality. In particular O denotes oldforms and Y denotes Yoshida lifts.}

Thus the inequality separates neither G from Y nor the origins of the oldforms. It is a necessary condition only. For instance the reciprocal normalized parameters $2,1/2,-2,-1/2$ have sum zero. Field traces can lose information even before comparing different primes.

\paragraph{From traces to joint matrices.}
Existence of a common positive definite invariant metric for a subgroup of $\mathrm{GL}_n(\R)$ is equivalent to compact closure. Conjugate into the orthogonal group in one direction and average the Euclidean form over the closure in the other. The involutions
$\left(\begin{smallmatrix}1&1\\0&-1\end{smallmatrix}\right)$ and $\operatorname{diag}(1,-1)$ each admit such a metric separately. Their product has unbounded powers.

A related identity explains why fitting a metric to an artificially paired covariance can be misleading. Let $T=T^\top=T^{-1}$, $C>0$ symmetric and $D=TCT$. The unique positive definite solution of $HCH=D$ is
\[
 H=C^{-1/2}(C^{1/2}DC^{1/2})^{1/2}C^{-1/2}.
\]
Indeed $C^{1/2}HC^{1/2}$ must be the positive square root. This is a matrix geometric mean~\cite{ka}. Since $TH^{-1}T$ is also a solution, $HTH=T$. Thus this symmetry is automatic for \emph{any} positive definite input. A singular covariance does not justify the inverse construction. Neither an identity built into the inputs nor separate traces provide a joint realization of the Hecke operators.

\clearpage\section{Integral word filtrations}\label{sec:orders}

For a permutation action on $n$ letters let $\rho$ act on the augmentation lattice with basis $e_i-e_n$ for $i<n$. Write $\mathcal A=\sum_{g\in G}\Z\rho(g)$ and $\mathcal S=\Q\mathcal A\cap M_{n-1}(\Z)$. For an ordered pair $(g,h)$ give a positive word containing $a$ copies of $g$ and $b$ of $h$ cost $p^a q^b$, including the empty word of cost one. Write $\mathcal A_B$ for the integer span of its word matrices of cost at most $B$, and set
\[
 r(B)=\dim_\Q\Q\mathcal A_B,\qquad
 B_{\Z}=\min\{B:\mathcal A_B=\mathcal A\},
\]
with empty minimum $\infty$. Generation of the order $\mathcal A$ and saturation in $\mathcal S$ are different questions.

For comparison, a finite sequence of subspaces $V_1,\ldots,V_s$ gives intersection dimensions $R_{ab}=\dim\bigcap_{j=a}^b V_j$. With zero exterior boundary at $a=0$ or $b=s+1$, the multiplicity
\[
 m_{ab}=R_{ab}-R_{a-1,b}-R_{a,b+1}+R_{a-1,b+1}
\]
is the codimension in the intersection of the sum of its two one-step extensions. This follows by taking their intersection. Telescoping recovers $R_{ab}=\sum_{i\le a,\,j\ge b}m_{ij}$. For an increasing flag, all nonzero multiplicities end at $s$ and record just rank jumps. This rational barcode misses changes of index.

\begin{theorem}\label{thm:a5}
For $G=A_5$ in its natural action, take $g$ any five-cycle, $h$ any three-cycle, and $(p,q)=(5,11)$. Exactly four integral thresholds occur. The trace of $v=g^2hgh^2gh$ distinguishes them. No shorter single positive word does so.
\end{theorem}

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
$B_{\Z}$ &3,025&6,655&6,875&15,125\\
\midrule
Pairs &120&120&120&120\\
$\tr\rho(gh)$ &1&$-1$&$-1$&0\\
$\tr\rho(g^2h)$ &$-1$&$-1$&0&1\\
$\tr\rho(v)$ &0&$-1$&1&4\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof by finite enumeration]
Represent each matrix by the row of its entries. For the 60 group elements the nonzero Smith entries are $1^{13},5^3$, with exponents denoting multiplicities. Take the row Hermite normal form as the target. For each of $24\cdot20$ pairs, use the first two trace rows to propose the column. Starting at the identity, append either letter whenever the cost stays at most the proposed threshold. The row Hermite form strictly below the threshold differs from the target in every case. Including the endpoint gives equality in every case. Computing the number of fixed letters minus one for $v$ gives the last row. For lengths two through seven, enumerate binary words up to cyclic rotation and omit pure powers, which have constant trace. Every resulting column of traces on the pairs takes fewer than four distinct values.
\end{proof}

The shapes are the degrees of the squarefree factors of $X^5+X^4-2X^2-2X-2$ modulo 5 and 11. We count pairs of permutations, not prime pairs. Independent choices of representatives of local classes can change mixed traces. Only simultaneous conjugation preserves the entire construction automatically.

\fig{fig3_galois_barcodes_and_integral_defects.pdf}{\textbf{Figure 4.} Rational rank as the cost increases for the four classes in Theorem~\ref{thm:a5}. Here the full rank and integral thresholds coincide. Two traces of costs 55 and 275 are cheaper than the single separating trace of cost $5^4 11^4$.}

\paragraph{A full rational span with an integral defect.}
Use the permutation group $M_{11}$ generated by $(1\,2\,\cdots\,11)$ and $(3\,7\,11\,8)(4\,10\,5\,6)$. Enumerate the 7,920 group elements by closure. Pair the shapes $1^2 3^3$ and $1^3 2^4$, reducing by simultaneous conjugation and weighting each orbit by its size. The limiting rational dimensions are as follows.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Dimension &6&12&16&23&30&42&100\\
\midrule
Pairs &6,600&7,920&2,640&7,920&7,920&23,760&15,840\\
\bottomrule
\end{tabular}
\end{center}
For each full-dimensional orbit the generated subgroup has order 660. Its flattened matrices have Smith entries $1^{75},3^{16},33^9$, whereas the whole group gives $1^{91},11^9$. Positive words exhaust the subgroup by finiteness. The inclusion of its order in $\mathcal A$ has index $3^{25}$. At 3 the larger lattice is unimodular, so the quotient is $(\Z/3\Z)^{25}$. All these pairs have $B_{\Z}=\infty$.

A finite delay also occurs. Take $\mathrm{GL}_3(\mathbb F_2)$ with shapes $(7)$ and $(1,2,4)$ on nonzero vectors, now acting on the eight Sylow 7-subgroups, with costs 2 and 13. The 2,016 pairs have four distinct rational profiles and five profiles including $B_{\Z}$. One common rational profile reaches full rank at 1,664 but splits into thresholds 2,704 and 5,408. To compute the filtration one may visit subgroup elements in order of minimum cost and keep only the first visit. A cheaper prefix representing the same element works for every continuation.

\paragraph{What the examples distinguish.}
In the $A_5$ example even the rational filtration varies with the choice of representatives. In the eight-point action the entire rational filtration of dimensions can agree while integral generation is delayed. In the eleven-point action full rational span can persist forever without integral generation. Thus three observations, the individual spectra, the rational rank profile and the limiting rational span together with its ambient lattice, each leave an ambiguity. Resolving it requires joint data on the chosen lattice.

\clearpage\section{Scope of verification}

The accompanying Lean development checks 40 elementary statements, including order inequalities, intersections, prefix identities, telescoping and integer witnesses. For a leading even block $W_{12}$ and an integer matrix $M$, the external interval calculation verifies $|10^9(W_{12})_{ij}-M_{ij}|<2$ entry by entry. Hence an integer vector $v$ gives the upper bound
\[
 10^9v^\top W_{12}v\le v^\top Mv+2\|v\|_1^2.
\]
The right side is $-46{,}276{,}472{,}898{,}870$ for the $K_9$ neighbour $(7,-106,238)$ and $-115{,}084{,}634{,}130{,}053$ for the $F_3$ neighbour $(3,52,-110)$. The formal checks concern the integer side and general implications. They do not formalize the analytic hypotheses, arithmetic of the numerical libraries, completeness of a catalogue or the enumerations. In particular a successful replay certifies neither a global correspondence nor local factors outside the specified finite families.

\end{document}